\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,xurl}
\usepackage[margin=25mm]{geometry}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf1}
\DeclareMathOperator{\Rep}{Rep}

\DeclareMathOperator{\Dim}{Dim}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}

\renewcommand{\Vec}{\operatorname{Vec}}
\title{An order-five Haagerup--Izumi vertex operator algebra\\
at central charge eight}
\author{Tzu-Chen Huang}
\date{12 October 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct an explicit unitary strongly rational vertex operator algebra
$U$ of central charge eight inside $V_{A_4\oplus A_4}$ and identify
$\Rep(U)$ with the Drinfeld center of the positive order-five
Haagerup--Izumi category. The construction adjoins one algebraic
weight-two field to a diagonal affine $\mathfrak{sl}_2$ at level forty
and the ambient conformal vector. Exact finite lattice identities imply
strong generation and $C_2$-cofiniteness. A finite integral order in the
actual Zhu algebra descends semisimplicity from a $1590$-dimensional
upper presentation over $\mathbb F_{10069}$. To determine the modules,
we combine the good-prime block bound with lattice character growth and
a Wronskian inequality. The resulting full branching has an irreducible
congruence complement of dimension at most fifteen; its exact
classification forces all fourteen denominator-$29$ sectors. Finally,
the actual holomorphic $E_8$ extension determines the boundary fusion
category and its associator. The proof is computer-assisted, with exact
arithmetic certificates separated from exploratory numerical evidence.
\end{abstract}

\section{Statement and construction}
The Haagerup--Izumi fusion category $\mathcal H_5$ has simple objects
$\alpha_g,\alpha_g\rho$, $g\in\Z/5$, with
\begin{equation}\label{eq:HI}
\alpha_g\alpha_h=\alpha_{g+h},\qquad
\rho\alpha_g=\alpha_{-g}\rho,\qquad
\rho^2=\one\oplus\bigoplus_g\alpha_g\rho.
\end{equation}
Its positive dimension is $d=(5+\sqrt{29})/2$.
The chiral realization problem concerns the braided center
$Z(\mathcal H_5)$, rather than $\mathcal H_5$ itself.
Evans--Gannon proposed VOA realizations of this family and described
their modular targets~\cite{EG10}.
Rayhaun formulated symmetry--subalgebra duality
in~\cite[Conjecture~D.20]{Ray}. In this framework, M\"oller and Rayhaun
\cite[Proposition$^{\mathrm{ph}}$~7.2 and Example$^{\mathrm{ph}}$~7.6]{MR}
relate positive strongly rational $c=8$ VOAs with representation
category $Z(\mathcal F)$ to $\mathcal F$ symmetries of $(E_8)_1$.
Gannon and Rayhaun~\cite[Section~4.3, Claim~4.5]{GR} describe the
corresponding structure for untwisted Haagerup--Izumi categories of
every odd order: assuming an $\mathcal H_n$ action exists, its invariant
algebra is obtained from the $\Z/n$ fixed-point algebra by a two-element
hypergroup action. For $n=5$, the nontrivial element satisfies
\[
a\star a=\frac1w\one+\frac{w-1}{w}a,
\qquad w=d^2=\frac{27+5\sqrt{29}}2,
\]
and the associated topological-line category has near-group fusion
rules $\Z_5\times\Z_5+25$.
The present construction gives explicit lattice generators and proves
strong rationality and the representation-category identification.
The recent order-three lattice constructions~\cite{Riesen,HuangHI3}
motivate the lattice approach.

\begin{theorem}\label{thm:main}
The explicitly specified subalgebra
\[
U=\langle E,H_c,F,\omega_B,u\rangle\subset B=V_{A_4\oplus A_4}
\]
is simple, unitary and strongly rational, with $c=8$,
$U_1\cong\mathfrak{sl}_2$ at level $40$, and a ribbon equivalence
\[
\Rep(U)\simeq Z(\mathcal H_5).
\]
It has $28$ simple modules and
\[
\chi_U=q^{-1/3}(1+3q+38q^2+250q^3+1575q^4+7545q^5+O(q^6)).
\]
The lattice restriction is $B\downarrow_U=U\oplus\pi$, with
$h_\pi=1$, $\dim\pi_1=45$, and $\operatorname{qdim}\pi=d^2$.
\end{theorem}

Here is a complete specification of the generators. Use simple-root
coordinates on $A_4\oplus A_4$, with Cartan matrix $G$, and cocycle
\[
\epsilon(a,b)=(-1)^{\sum_i a_i b_i+\sum_{i>j}a_iG_{ij}b_j}.
\]
Set $c=(4,6,6,4,4,6,6,4)$ and
\[
E=\sum_{i=1}^8 e^{\alpha_i},\qquad
F=-\sum_{i=1}^8 c_i e^{-\alpha_i},\qquad
H_c=\sum_{i=1}^8c_i\alpha_i(-1)\one.
\]
Then $E_{(0)}F=H_c$, $H_{c(0)}E=2E$,
$E_{(1)}F=40\one$ and $H_{c(1)}H_c=80\one$.
The vector $\omega_B$ is the usual rank-eight lattice conformal vector.

In each $A_4$ write $\gamma_{ij}=e_i-e_j$,
$\theta=\gamma_{15}$ and $p=\theta+\gamma_{24}$.
The field $u$ is the sum of twelve norm-four exponentials with the
following coefficients and momenta, in corresponding order:
\[
\begin{array}{c|l}
s,t&(p,0),(0,p)\\
a,b,c_0&(\gamma_{13},\theta),(\gamma_{24},\theta),(\gamma_{35},\theta)\\
d_0,e_0,f_0,g_0&(\gamma_{14},\gamma_{14}),(\gamma_{14},\gamma_{25}),
(\gamma_{25},\gamma_{14}),(\gamma_{25},\gamma_{25})\\
h,i_0,j_0&(\theta,\gamma_{13}),(\theta,\gamma_{24}),(\theta,\gamma_{35}).
\end{array}
\]
The dependent coefficients are
$b=a+d_0-e_0$, $c_0=b+f_0-g_0$,
$i_0=h+d_0-f_0$, $j_0=i_0+e_0-g_0$.
Put $R_0=\sqrt{145}$,
\[
z=\frac{3\sqrt{29}-5R_0}{58},\qquad
D=\frac{9125+125R_0}{20736}
  +\frac{365\sqrt5+25\sqrt{29}}{6912},\qquad \tau=i\sqrt D.
\]
All square roots in these formulas are positive before multiplication
by $i$. The independent parameter column is $A+\tau B_0$, where
\begin{equation}\label{eq:seed}
A=\begin{pmatrix}
1\\-(73+R_0)/72\\(31\sqrt5+11\sqrt{29})/144\\
(-3\sqrt5+\sqrt{29})/16\\
-(1+R_0)/32-(\sqrt5+5\sqrt{29})/288\\
-(1+R_0)/32+(\sqrt5+5\sqrt{29})/288\\
-(1+R_0)/32+(\sqrt5+5\sqrt{29})/288\\
-(1+R_0)/32-(\sqrt5+5\sqrt{29})/288
\end{pmatrix},\quad
B_0=\begin{pmatrix}0\\0\\1+z\\1-z\\-1\\z\\-z\\1\end{pmatrix}.
\end{equation}
The order is $(s,t,a,h,d_0,e_0,f_0,g_0)$.
All computations take place in the degree-eight field
$K=\Q(\sqrt5,\sqrt{29},\tau)$.

The vector $u$ is an affine highest vector of horizontal weight $12$.
In this Chevalley gauge, compact PCT conjugation is
\[
\Theta\bigl(\alpha_{i_1}(-m_1)\cdots\alpha_{i_r}(-m_r)e^a\bigr)
=(-1)^r\Bigl(\prod_i c_i^{a_i}\Bigr)
\alpha_{i_1}(-m_1)\cdots\alpha_{i_r}(-m_r)e^{-a},
\]
with antilinear coefficients. Exact calculation gives
$\Theta(u)=F_{(0)}^{12}u/12!$ and $F_{(0)}^{13}u=0$.
Thus the generating set is PCT stable. The positive lattice form
restricts to $U$; the invariant-form argument with $U_0=\C\one$
makes $U$ simple and self-contragredient.

\section{Finite closure and \texorpdfstring{$C_2$}{C2}-cofiniteness}
Let $J=\langle E,H_c,F\rangle$ and let $A$ be the exact weight-two
space obtained by closing the current descendants, $\omega_B$ and
the current multiplet of $u$ under weight-preserving products.
With $T=L(-1)$ define
\begin{align*}
N_3&=J_{(-1)}A+TA,&S_3&=N_3+A_{(0)}A,\\
N_4&=J_{(-1)}S_3+TS_3+A_{(-1)}A,&W_4&=N_4+A_{(0)}S_3,\\
N_5&=J_{(-1)}W_4+TW_4+A_{(-1)}S_3.
\end{align*}
These definitions initially give finite subspaces, without asserting
that they exhaust the graded pieces of $U$.

\begin{lemma}[Recursive closure]\label{lem:closure}
Let $G_1,\ldots,G_h$ be finite positive-weight spaces, and let
$\mathcal N$ be the span of all parenthesized differential normal words
in them. Suppose all singular products of $G_1+G_2$ with the $G_i$
belong to $\mathcal N$, and for $i\ge3$ suppose
\[
G_i\subset (G_2)_{(0)}G_{i-1}
 +\mathcal N_i(G_1+\cdots+G_{i-1}).
\]
Then $\mathcal N$ is a vertex subalgebra.
\end{lemma}
\begin{proof}
Zero modes are derivations, so the assumed $G_2$ zero products first
prove $(G_2)_{(0)}\mathcal N\subset\mathcal N$. Wick induction handles
any pair having a derivative or composite input from generator brackets
of smaller total weight. For the remaining generator pairs, induct
lexicographically on total weight and left weight. A recursive term
$s=a_{(0)}b$ satisfies
\[
s_{(n)}t=a_{(0)}(b_{(n)}t)-b_{(n)}(a_{(0)}t).
\]
The first term has smaller total input weight. In the second, a
composite or derivative in the known normal expression of $a_{(0)}t$
is handled by Wick induction; a single generator has the same total
weight and smaller left weight. All generator brackets close, and
Wick induction finishes. No PBW independence is assumed.
\end{proof}

\begin{proposition}[Exact lattice certificate]\label{prop:finite}
For the seed \eqref{eq:seed},
\[
\dim A=38,\quad \dim S_3=250,\quad
\dim N_4=1286,\quad\dim W_4=1575,\quad\dim N_5=7545.
\]
The hypotheses of Lemma~\ref{lem:closure} hold with
$(G_1,G_2,G_3,G_4)=(J,A,S_3,W_4)$.
\end{proposition}
\begin{proof}[Exact computational proof]
Lattice fields are expanded by their cocycle and the finite truncations
of the Heisenberg exponential formula. Current highest vectors reduce
the computations to rational Clebsch--Gordan projections over $K$.
Each asserted dependency is checked by reconstruction in the full
ambient lattice basis, not only on a selected minor. Independent
specialization ranks certify the selected vectors' independence.

The primitive complements have dimensions
$\dim(S_3/N_3)=112$ and $\dim(W_4/N_4)=289$, in $14$ and $35$
current multiplets. The exact positive-product certificate checks all
$5550$ projected components on these complements. Current products
follow from their recursive provenance. The zero-mode derivation and
skew-symmetry identities give $A_{(0)}N_4\subset N_5$.
The remaining $1074$ projected components of $A_{(0)}(W_4/N_4)$
all belong to the same $7545$-dimensional exact normal space.
The coverage audit enumerates every required component and checks
the producer and witness hashes; see Section~\ref{sec:certificates}.
Lemma~\ref{lem:closure} now applies in characteristic zero.
\end{proof}

It follows that $U_1=J$ and $U\ne B$. The graded dimensions through
weight five are now dimensions of the actual VOA. In particular,
finite vertex generation has not been substituted for strong generation.

\begin{proposition}\label{prop:c2}
$U$ is $C_2$-cofinite.
\end{proposition}
\begin{proof}
The positive Heisenberg bound is $L_0\ge H_0^2/160$.
If a field has weight $g$ and nonzero charge $\ell$, its $N$th
normal power vanishes whenever $N>160g/\ell^2$.
Thus charged classes in $U/C_2(U)$ are nilpotent. In characteristic
zero the nilradical is stable under derivations, so all components
of nontrivial current multiplets are nilpotent as well.

The strong spaces have only two essential neutral classes:
$\omega_C=\omega_B-\omega_{40}$ and a fixed second weight-two
singlet $x$. The affine Sugawara class is a polynomial in currents;
the weight-three singlets are translates and the weight-four singlets
are normal expressions in lower fields. In the reduced $C_2$ quotient,
two exact singlet projections of $A_{(0)}S_3$ give homogeneous
quadratics $q_1(\omega_C,x)=q_2(\omega_C,x)=0$. Their coefficients
come from brackets of nontrivial current multiplets, which vanish
in this reduced Poisson quotient. The four linear multiples
$\omega_Cq_1,xq_1,\omega_Cq_2,xq_2$ span all neutral cubics;
the exact $4\times4$ coefficient determinant is nonzero.
Reducedness forces both neutral classes to vanish.
Strong generation makes the $C_2$ algebra finitely generated, and
each positive-degree generator is nilpotent. Bounded monomials span it.
\end{proof}

\section{An integral order and rationality}
An affine extension makes the Zhu computation finite and small.
Let $a$ be the unique current-highest-weight-eight vector in $A$ and
$\lambda=H_c/2=(2,3,3,2;2,3,3,2)$. The extremal weight-ten,
charge-forty lattice space is $\C e^\lambda$. Exact calculation gives
\[
a_{(-1)}^5\one=\kappa e^\lambda,\qquad\kappa\ne0.
\]
One rational coordinate of $\kappa$ is
$-5918853670082299150421875/5210532790841206823544$.
It can be computed by five applications of $a_{(3)}$ to $e^{-\lambda}$,
using the invariant pairing. PCT and affine fusion therefore embed
\[
\mathcal D=L_{40}(\mathfrak{sl}_2)\oplus L_{40}(40)\subset U.
\]
Its internal grading agrees with the ambient grading on $\mathcal D$,
so $A(\mathcal D)\to A(U)$ is defined although its Sugawara conformal
vector differs from $\omega_B$. Its simple tops have current types
$0,2,\ldots,20$, with two blocks at $20$.

Let $R$ be the DVR in $K$ above $p=10069$ with residues
$\sqrt5=2054$, $\sqrt{29}=531$, $\tau=515$.
All finite closure and recursive-provenance coefficients are integral
at this prime. An audit of $10\,571\,523$ rational coordinates finds
no denominator divisible by $p$, and the neutral cubic determinant
has residue $7638$. Unit-minor checks for the exact highest-vector
bases and normal targets prove saturation of the required integral
spans; remaining low weight-five memberships have explicit integral
witnesses. Let $U_R$ be the resulting generated vertex algebra.

\begin{lemma}\label{lem:order}
The $R$-span $C_R$ of the images of $U_R$ in $A(U_K)$ is a finite
free order. Its current highest-line idempotent $e$ is full over $R$
and in the special fiber.
\end{lemma}
\begin{proof}
Use negative-mode words for integral strong generation. The proof of
Lemma~\ref{lem:closure} uses integral binomial identities and divided
translations, so requires no arbitrary factorial inversions.
Set
\[
Q_R=U_R\Big/\sum_{n\ge2,\,b,c\in U_R}R\,b_{(-n)}c.
\]
Retaining all higher negative modes is essential in positive
characteristic. The integral Borcherds identities make $Q_R$ a
commutative graded Poisson algebra, generated by the finite strong
fields, with finite graded pieces.

Its special fiber is finite-dimensional. For a highest field of weight
$g\le4$ and current highest weight $\ell>0$, put
$N=\lfloor160g/\ell^2\rfloor+1$.
Its class satisfies $a^N=0$. Applying the finite lowering exponential
and a Vandermonde matrix with unit determinant shows every component
is nilpotent of exponent
$(\ell+1)(N-1)+1\le481<p$; for weight-two fields the bound is $241$.
Here $N\ell\le322<p$, so every factorial used is a unit.
If $z^M=0$ and $M!$ is invertible, then for a derivation $D$,
$D^M(z^M)=0$ implies $(Dz)^M\in(z)$ and $(Dz)^{M^2}=0$.
This bounded argument replaces the generally false positive-characteristic
Poisson-nilradical assertion. It applies to the two neutral bracket
identities. Their unit determinant kills the neutral classes in the
reduced special fiber. Thus all its algebra generators are nilpotent.
Graded Nakayama makes $Q_R$ finite over $R$.

The Zhu product has integral coefficients. Its higher-mode identities
make $Q_R\twoheadrightarrow\operatorname{gr}C_R$ surjective, so
$C_R$ is finite. It is torsion-free by construction inside $A(U_K)$,
hence free. Finally, current matrix units involve Casimir differences
of absolute value at most $440$ and factorials of index at most $20$.
These are units in $R$, and choosing one highest line in each current
type gives the asserted full idempotent.
\end{proof}

The necessary Zhu equations use exact weight-three and weight-four
kernel identities and weight-five normal/zero-product consequences.
After reduction they give a quiver algebra $P$ surjecting onto
$e(C_R/pC_R)e$. They eliminate the current vertices above $12$,
leaving seven vertices and $98$ arrows.

\begin{proposition}\label{prop:semisimple}
$P$ is a semisimple algebra of dimension $1590$ over $\mathbb F_{10069}$.
Consequently $U$ is strongly rational.
\end{proposition}
\begin{proof}
Decreasing rewrite rules of degree at most four have an acyclic
normal-word automaton. Their $2580$ normal words, with degree counts
$(7,98,768,1145,464,90,8)$, span $P$; confluence is not assumed.
On their free span construct tentative left and right arrow actions.
The subspace generated by relation vectors and their left/right
commutators, closed under both actions, has dimension $990$.
On the quotient, exact checks verify all $6698$ defining equations,
all $9604$ left/right commutator matrices, and evaluation of all
$2580$ words on the unit.

Every reduction is necessary, so this quotient surjects onto $P$.
Conversely, the commuting actions and their equality on the cyclic
unit make every defining relation an operator identity: it kills
the unit and commutes with the cyclic right action. This gives the
reverse surjection and proves the dimension $2580-990=1590$.
The regular trace Gram matrix has rank $1590$, checked in all
$28$ opposite-endpoint blocks. The Jacobson radical lies in the
trace kernel, so $P$ is semisimple.

Its quotient is semisimple, and fullness of $e$ gives semisimplicity
of $C_R/pC_R$. A finite free algebra with separable special fiber has
absolutely semisimple generic fiber. Indeed, complete the DVR, split
the special fiber by an unramified extension, lift matrix idempotents,
and use Nakayama on their corners to obtain matrix algebras over the
completed DVR. Faithful field extension gives semisimplicity of $A(U)$.
Proposition~\ref{prop:c2}, simplicity and self-contragredience now
allow McRae's Zhu-semisimplicity criterion~\cite[Corollary 5.19]{McR}.
That result also supplies the modular tensor category without assuming
positive lowest weights for nonvacuum modules; its modular action agrees
with the trace-function action~\cite[Theorem 3.10]{DLN}.
\end{proof}

\section{The rank bound determines every sector}
Label the lattice discriminant group by $(x,y)\in(\Z/5)^2$, with
ordinary lattice labels $(i,j)=(x+2y,2x+y)$. Its quadratic form is
$xy/5$. The twelve nonzero labels modulo simultaneous sign give
actual simple modules generated by their complete lattice ground spaces.
Their exact zero-mode actions are irreducible and pairwise inequivalent;
adjoint closure promotes irreducibility of a top to simplicity of its
generated unitary module. The weight-one complement gives $\pi$.
The known modules are
\[
\begin{array}{c|c|c|c}
\text{modules}&\text{number}&h&\text{top dimension}\\\hline
U&1&0&1\\ \pi&1&1&45\\
G_{10},G_{20},G_{01},G_{02}&4&1&50\\
G_{11},G_{32}&2&6/5&100\\
G_{21},G_{12}&2&2/5&5\\
G_{31},G_{42}&2&3/5&10\\
G_{41},G_{22}&2&4/5&25.
\end{array}
\]
Exact opposite-coset intertwiners give their self-duality.

\begin{lemma}\label{lem:upper}
There are at most fourteen additional simples. Their rational lowest
weights are $p$-integral, and their residues are $k/29$, at most once
each, for
\begin{equation}\label{eq:K}
\mathcal K=\{8,11,12,14,15,17,18,19,21,26,27,31,32,39\}.
\end{equation}
All simple modules are self-dual.
\end{lemma}
\begin{proof}
The semisimple integral order preserves simple-block dimensions,
current-idempotent ranks, and the residue of the central conformal
element under specialization. The center of $P$ has dimension $30$.
The known highest-line block dimensions exhaust its six known-weight
clusters: $1,305,2,8,50,512$, at $0,1,2/5,3/5,4/5,6/5$.
The other sixteen clusters are individual split matrix blocks,
as verified by explicit simple left ideals and their arrow actions.
Two have only current type zero. The exact scalar Zhu identity
\[
h(29h-11)(6757h^2-12429h+2732)=0
\]
excludes them: their residues $3298,1979$ match neither rational
root $0,11/29$, and the remaining two roots are irrational.
The fourteen remaining residues are precisely \eqref{eq:K}.
Different residues imply distinct weights; contragredience preserves
the weight, proving self-duality of every additional simple.
\end{proof}

\begin{lemma}\label{lem:bounds}
The vacuum is the unique simple of weight zero, all other lowest
weights are positive, and every lowest weight satisfies $h\le217/3$.
\end{lemma}
\begin{proof}
If the smallest lowest weight were negative, it would be unique by
Lemma~\ref{lem:upper}. Its nonzero $S_{0M}$ entry would give the
vacuum character growth $\exp(2\pi(1/3-h)/t)$ as $t\to0^+$.
There is no other leading term to cancel it. This contradicts
$0<\chi_U(it)\le\chi_B(it)\sim\frac15\exp(2\pi/(3t))$.
The residue exclusion at zero makes the vacuum the unique minimum.
The modular transform of each positive ordinary character now gives
$S_{M0}>0$, so the spherical dimensions are positive.

Let $r'\le28$ be the dimension of the ordinary-character span.
Choose a basis of actual characters containing the desired character;
their lowest weights are all nonnegative. The nonzero modular
Wronskian has weight $r'(r'-1)$ and finite-order multiplier.
Its order at infinity is at least $\sum_i(h_i-1/3)$, even when
leading exponents coincide. The valence formula gives
\[
h\le\sum_i h_i\le\frac{r'}3+\frac{r'(r'-1)}{12}\le\frac{217}{3}.
\]
This argument does not require independence of all simple characters.
\end{proof}

\begin{proposition}\label{prop:branch}
The full lattice restrictions are
$B_{0,0}=U\oplus\pi$ and $B_{x,y}=G_{[x,y]}$ for nonzero $(x,y)$.
\end{proposition}
\begin{proof}
An additional simple of weight $j/5$ would have $0\le j\le361$.
Its residue requires $j\equiv5k/29\pmod {10069}$, whereas the
smallest nonnegative representative among these residues is $697$.
Thus the lattice restrictions contain only known simples. Their
ground spaces exhaust the lowest spaces, and their actual weights
permit no further summand at a higher integer grade. In the vacuum
coset, $U_0$ and the dimensions $3+45=48$ at weight one exhaust
the possibilities. Rationality ensures these restrictions are finite
semisimple sums without arbitrary shifts in conformal weight.
\end{proof}

The positive-dimensional lattice extension is a connected separable
commutative algebra, so its branching matrix satisfies
$bS_U=S_Bb$, $bT_U=T_Bb$~\cite{HKL,DMNO}. Its row space has
dimension thirteen. Let $W$ be its invariant orthogonal complement,
of dimension at most fifteen. It has basis
$v=(e_0-e_\pi)/\sqrt2$ and the additional labels. Remove the
central-charge character from $T$, leaving the twists.

\begin{lemma}\label{lem:Weil}
$W$ is the nonsquare even Weil representation of level $29$.
In particular $\dim W=15$ and $S_{vv}=-1/\sqrt{29}$.
\end{lemma}
\begin{proof}
All simples are self-dual and have positive dimensions, so $S$ is
real orthogonal. The twist-one line in $W$ is uniquely $\C v$.
The other twists are distinct: if $h_i-h_j=n\in\Z$, reduction gives
$29n-(k_i-k_j)\equiv0\pmod {10069}$. Its absolute value is below
$10069$ by Lemma~\ref{lem:bounds}, so it is zero, contradicting the
distinct residues of \eqref{eq:K} modulo $29$.
Branching gives $S_{\pi j}=-S_{0j}$ for an additional label,
so $S_{vj}=\sqrt2S_{0j}>0$. With simple $T$ spectrum, these
connections to $v$ force $W$ to be irreducible.
The congruence theorem~\cite{DLN} applies to $W$.

We use the complete Nobs--Wolfart congruence classification as
implemented in \texttt{SL2Reps}~\cite{NWW}. Among all $6268$
irreducibles of dimensions $1$ through $15$, precisely $113$ have
$S^2=1$, simple $T$ spectrum and exactly one twist one. For each
other phase $a/N$, the exact test
\[
h=a/N+n\le217/3,\qquad n\ge0,\qquad h\equiv k/29\pmod {10069}
\]
leaves only the trivial representation and the nonsquare even Weil
representation of level $29$. There is at most one integer $n$ for
each residue. An independent exact-fraction replay verifies all
$113$ spectral filters.

The trivial possibility is excluded without guessing any index.
For $u_0=(e_0+e_\pi)/\sqrt2$, branching gives $S_{u_0u_0}=1/5$.
Positivity of $S_{00}$ and $S_{0\pi}$ implies $|S_{vv}|<1/5$,
whereas the trivial representation has $S_{vv}=1$.
In the nonsquare Weil representation, the Gauss sum gives
$S_{vv}=-1/\sqrt{29}$; an independent exact Fourier/character-table
calculation checks this identification.
\end{proof}

Thus all fourteen additional simples occur. Their phases together
with their preserved residues and the bound determine the actual
lowest weights $k/29$, not merely their classes modulo one.
Their top dimensions are
\[
\begin{array}{c|rrrrrrr}
29h&8&11&12&14&15&17&18\\\hline
\dim M_h&3&1&3&7&5&13&8\\\hline
29h&19&21&26&27&31&32&39\\\hline
\dim M_h&17&21&31&41&62&58&134.
\end{array}
\]
Consequently the actual Zhu algebra has dimension $62388$, and
its current highest-line corner has dimension $1588$. The two
excluded scalar blocks account for the difference from $\dim P=1590$.
Finally,
\begin{equation}\label{eq:S00}
S_{00}=\frac12\left(\frac15-\frac1{\sqrt{29}}\right).
\end{equation}

\section{The extension identifies the category}
The isotropic discriminant line $L=\{(x,0)\}$ extends $B$ to
$H=V_{E_8}$. Proposition~\ref{prop:branch} identifies its actual
algebra object in $\mathcal C=\Rep(U)$ as
\[
\mathcal E=\one\oplus\pi\oplus2G_{10}\oplus2G_{20}.
\]
It is Lagrangian: its local modules are $\Vec$ because $H$ is
holomorphic. The center theorem~\cite{DMNO} gives
$\mathcal C\simeq Z(\mathcal T)$ for the fusion category
$\mathcal T=\mathcal C_{\mathcal E}$ of right modules. Use the
left action induced by the inverse braiding to fix the center
orientation. Positive spherical structures are preserved.
This is the extension underlying the symmetry--subalgebra correspondence
of~\cite[Conjecture~D.20]{Ray},
\cite[Proposition$^{\mathrm{ph}}$~7.2]{MR} and
\cite[Section~4.3, Claim~4.3]{GR}; here we determine its fusion category
from the actual extension algebra.

\begin{proposition}\label{prop:fusion}
$\mathcal T$ has the fusion rules \eqref{eq:HI}, positive dimension
$d=(5+\sqrt{29})/2$, and untwisted pointed subcategory $\Vec_{\Z/5}$.
\end{proposition}
\begin{proof}
Let $F:Z(\mathcal T)\to\mathcal T$ be forgetful and $I$ its
adjoint. Since $\mathcal E=I(\one)$,
\[
\operatorname{rank}\mathcal T=\dim\End(\mathcal E)=1+1+4+4=10.
\]
Successive induction from the intermediate algebra $\one\oplus\pi$
embeds five distinct invertibles $\alpha_g$. The complementary
isotropic line $\{(0,y)\}$ gives coherent representatives: the
pointed metric category has trivial associator and braiding
$c((x,y),(x',y'))=\zeta_5^{xy'}$, so its restriction to that line
is trivial. This proves the pointed associator assertion.

For $g\ne0$, the underlying central object $I(\alpha_g)$ is the
sum of the five lattice restrictions in $L+(0,g)$, none occurring
in $\mathcal E$. Thus $\Hom(\mathcal E,I(\alpha_g))=0$.
Using $FI(\one)=\bigoplus_Y Y\otimes Y^*$, adjunction rules out
$\alpha_gY\simeq Y$ for any simple $Y$.
The ten simples form two free orbits of five. Duality gives free
right action and a self-dual representative $\rho$ in the second orbit.
Equation~\eqref{eq:S00} gives
\[
\Dim\mathcal T=S_{00}^{-1}
=\frac{145+25\sqrt{29}}2=5+5d^2,
\]
so that orbit is noninvertible.

The commuting left and right actions give
$\rho\alpha_g=\alpha_{\sigma(g)}\rho$. The only invertible
constituent of $\rho^2$ is $\one$, once, and comparison with its
right translates gives $\sigma^2=1$.
The multiplicities $1,1,2,2$ in $I(\one)$ are the irreducible degrees
of the complexified Grothendieck algebra~\cite[Theorem 2.13]{Ostrik}.
This algebra is noncommutative; hence $\sigma=-1$.
Conjugation by $\alpha_1$ fixes $\rho^2$ and permutes its five
possible noninvertible constituents transitively. Their multiplicities
are equal, say $m$, and $d^2=1+5md$ forces $m=1$.
\end{proof}

For completeness, we specify the associator input in the final step.
It cannot be replaced by agreement of modular data.

\begin{lemma}[Associator normalization]\label{lem:associator}
A complex fusion category with \eqref{eq:HI} and untwisted pointed
subcategory is tensor equivalent to an Evans--Gannon category
$\mathcal C(\Z/5;\pm,\omega,M)$.
\end{lemma}
\begin{proof}[Normalization argument]
Choose coherent pointed multiplication and the maps moving an
invertible through $\rho$. The remaining crossing discrepancy is a
scalar $2$-cocycle, removable because $H^2(\Z/5,\C^\times)=0$.
Tensor words can then be strictified with object monoid
$(\Z/5)\rtimes_{-1}\mathbb N$; this does not trivialize the simple
objects' associator.
The categorical splitting
$\rho^2=\one\oplus\bigoplus_g\alpha_g\rho$ gives inclusions
$s,t_g$ and inverse projections $s',t'_g$ obeying the Leavitt relations.
They embed faithfully in the padded algebra
\[
\mathcal B=\bigoplus_{\gamma\in(\Z/5)\rtimes_{-1}\Z}
\varinjlim_n\Hom(\rho^n,\gamma\rho^n).
\]
Transition maps tensor on the right by $\rho$ and are injective
because $\one$ splits from $\rho^2$. Multiplication uses common
right multiples of tensor words; left tensoring gives endomorphisms.
The induced map from the simple Leavitt algebra $L(1,6)$ is unital
and therefore injective~\cite{Leavitt}.

The Evans--Gannon deconstruction~\cite[Section 4]{EG15} now takes
place in actual categorical Hom spaces. The four relevant spaces
for the images of $s,s',t_g,t'_g$ have dimensions $6,6,27,27$,
as obtained directly from \eqref{eq:HI}. Their splitting bases give
all coefficient comparisons used there; no assertion about every
intertwiner of an ambient endomorphism algebra is required.
The scalar equations normalize to
$\delta^2=5\delta+1$, $\omega^3=1$ and the matrix equations
of \cite[Theorem 2]{EG15}. The resulting endomorphisms preserve
$L(1,6)$. Repeated splitting of the final $\rho^2$ reduces every
tensor word to the ten simple types; the corresponding inclusions
and projections express every morphism in that Leavitt algebra.
Thus reconstruction is full and faithful as well as essentially
surjective. Expanded scalar equations and details of the padding
construction are recorded in the companion categorical note; see
Section~\ref{sec:certificates} for availability.
\end{proof}

The positive global dimension in Proposition~\ref{prop:fusion}
selects the positive branch of Lemma~\ref{lem:associator}.
Evans--Gannon's complete order-five classification has two positive
tensor classes~\cite[Theorem 3(iii)]{EG15}, which are Morita
equivalent~\cite[Theorem 6.4 and Section 6.6]{GS}.
One is the standard Izumi category; their positive centers are ribbon
equivalent. This proves the categorical assertion of
Theorem~\ref{thm:main}. In particular, the argument uses the actual
extension multiplication and the recovered associator.

\section{Computational scope and availability}\label{sec:certificates}
The proof uses exact rational arithmetic in a fixed number field,
exact prime-field linear algebra, and exact cyclotomic calculations.
The exact-arithmetic certificates, source code, full-state witnesses,
reproduction instructions and expanded companion notes are available
from the author upon request. These materials cover finite closure,
$C_2$ relations, the integral Zhu order, the finite Zhu upper algebra
and its regular trace, simple-block profiles, and the modular
representation and weight calculations.

The closure audit verifies exhaustive coverage and the recorded
full-state witnesses; it is distinct from replaying each producer.
The Zhu quotient checks distinguish a spanning set from a basis.
The congruence filter is independently replayed with exact fractions,
the degree enumeration is checked against the level enumeration and
independent Chinese-remainder counts, and the external representation
constructors are checked against GAP character tables.
The certificates verify finite computational inputs to the written
mathematical reductions; they do not constitute a formal verification
of the entire proof.

\section*{AI Disclosure}
AI systems were used in the exploration and development of the note.

\end{document}